\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\A}{\mathcal A}
\newcommand{\Hh}{\mathcal H}
\newcommand{\D}{\mathcal D}
\newcommand{\Y}{\mathcal Y}
\newcommand{\tp}{\mathsf T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\br}{k_{\mathrm{br}}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\diag}{diag}
\allowdisplaybreaks[1]
\title[Commutator ranks for two prime powers]{Commutator ranks of divisor monodromy\\ under exchange of two prime exponents}
\hypersetup{pdftitle={Commutator ranks of divisor monodromy under exchange of two prime exponents},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the twentieth paper in the series \emph{Complex Geometry of Integers}.}
\date{}
\begin{document}
\begin{abstract}
We compare two families of local monodromy matrices of a triangular
system indexed by divisibility. At the centres $p^a q^b$ and $p^b q^a$
we use the same relative displacements of the base point and the same
linear combination of the monodromy differences from the identity
and their pairwise commutators. We determine the least number of
generic base points that permits different ranks. For distinct odd primes
$p,q$, $a>b\ge1$ and $a+b\ge5$, the answer is $\max(5,b+2)$
if $a=b+1$ and $3+\max(1,\lceil(b-1)/2\rceil)$ otherwise.
One commutator of two linear combinations attains the bound.
The lower bound permits skew coefficient matrices of arbitrary rank.
It uses the support of an annihilating row on a product of two chains
and applies even when the number of base points exceeds both primes.
For a single commutator of two combinations whose coefficients
each sum to zero, we compute the dimension of the separating
planes at every sample size above or at the threshold.
\end{abstract}
\maketitle

\section{The rank comparison}

The proper divisors of $p^a q^b$ and $p^b q^a$ have isomorphic
orders. A matrix of strict divisibility therefore has the same
Jordan form on the two orders. In the differential system below,
each divisor also determines the positions of a set of poles.
Moving the base point conjugates the local monodromy and records
information about these positions. We determine the minimum number of base
points needed to distinguish the two assignments of exponents by
comparing ranks.

For an integer $m\ge2$ let $V_m$ have basis $e_d$, $2\le d\le m$,
over $\C$, with dual basis $e_d^*$. Write
\[
 w_f=\sum_{\substack{d\mid f\\1<d<f}}e_d,\qquad
 X_f=w_f e_f^*,\qquad
 K_f(z)=\frac{\pi}{f}\cot\frac{\pi z}{f}
             -\frac1z-\frac1{z-f}-\frac1{z+f}.
\]
The last definition makes sense for every positive real $f$.
The system on $\C\setminus\Z$ is
\begin{equation}\label{eq:connection}
 2\pi\ii\,\frac{\dd Z}{\dd z}=L_m(z)Z,\qquad
 L_m(z)=\sum_{f=2}^m K_f(z)X_f .
\end{equation}
The poles of $K_f$ are $jf$, $j\in\Z$, $|j|\ge2$, each of residue
one. Let $I+N_m(y)$ be the transport along
$z=m+my\exp(\ii\theta)$, $0\le\theta\le2\pi$, for $0<|my|<1$.
All matrices at one centre use the same constant frame.

Fix distinct odd primes $p,q$ and integers $a>b\ge1$ with
$r=a+b\ge5$. Set
\[
 m=p^a q^b,\qquad m'=p^b q^a.
\]
Choose $k$ points $y_0,\ldots,y_{k-1}$ in
$0<|y|<1/\max(m,m')$. In each system write $N_i=N_m(y_i)$ or
$N_i=N_{m'}(y_i)$, as appropriate. For $v\in\C^k$ put
$N(v)=\sum_i v_iN_i$. The test matrix is
\begin{equation}\label{eq:test}
 Z(c,B)=N(c)+\sum_{i<j}B_{ij}[N_i,N_j],\qquad
 B^\tp=-B,\qquad [A,D]=AD-DA.
\end{equation}
The coefficients $c,B$ can be chosen after the samples are given
and must be the same in both systems. A change of frame common to
all the samples at one centre preserves the rank.

Let $\br$ be the smallest $k$ for which some such test gives
different ranks at generic tuples. Here generic means outside a
proper complex analytic subset of the product of the indicated
punctured discs. The assertions also hold generically in any
open interval of admissible positive real displacements.

\begin{theorem}\label{th:main}
With the above hypotheses,
\begin{equation}\label{eq:threshold}
 \br=\kappa=
 \begin{cases}
 \max(5,b+2), & a=b+1,\\
 3+\max\{1,\ceil{(b-1)/2}\}, & a\ge b+2 .
 \end{cases}
\end{equation}
At $k=\kappa$ one can use $[N(v),N(w)]$ with
$v,w\in\Hh=\{v\in\C^k:\sum_i v_i=0\}$. The two ranks can be taken
to be $\rho-1,\rho$, in that order, where
\begin{equation}\label{eq:rho}
 \rho=a(b+1)-4-\min(3,b+1).
\end{equation}
For $k<\kappa$ the two ranks agree simultaneously for all $c,B$
at generic tuples.
\end{theorem}

An independent pair $v,w\in\Hh$ spans a plane $\Pi$.
Changing its basis multiplies $[N(v),N(w)]$ by a nonzero
determinant. Call $\Pi$ separating if this commutator has different
ranks at the two centres. Dimensions of constructible sets are
those of their Zariski closures over $\C$. Put
\[
 c_*=\begin{cases}
 \max(2,b-1),&a\ge b+2,\\
 3,&a=b+1,\ b=2,\\
 4,&a=b+1,\ b=3,\\
 2b-3,&a=b+1,\ b\ge4 .
 \end{cases}
\]
Thus $\kappa=3+\ceil{c_*/2}$.

\begin{theorem}\label{th:dimension}
For each fixed $k\ge\kappa$ and generic samples, the separating
planes have codimension $c_*$ in $\operatorname{Gr}(2,\Hh)$.
Their dimension is $2(k-3)-c_*$, and the subset giving ranks
$\rho-1,\rho$ in this order has the same dimension. At $k=\kappa$
the separating set is nonempty and finite for even $c_*$ and
has dimension one for odd $c_*$.
\end{theorem}

For instance, at $r=9$ the pair $(a,b)=(5,4)$ requires six
samples. Each of $(6,3),(7,2),(8,1)$ requires four.
The difference between the two cases in \eqref{eq:threshold} comes
from the first degree at which the two labelled orders differ.
When $a=b+1$, a row supported at that degree must satisfy an
alternating relation. When $a\ge b+2$, it can be supported on a
single pure power.

The thirteenth paper of this series \cite{Hao} used the
same comparison for squarefree centres. Its three-point criterion
for odd centres involves adjacent levels of a Boolean lattice.
Here repeated prime factors give a product of two chains, and
the minimum number of points is unbounded even for fixed primes.
For example, at total exponent $2t+1$ with $t\ge3$, the pairs
$(t+1,t)$ and $(2t,1)$ require $t+2$ and four points, respectively.

Rank properties of successive levels of products of chains belong
to the classical theory of graded orders \cite{PSS,Stanley}.
We will need the individual rows of the cover matrices and their
behaviour under simultaneous changes of the two systems.
We first compute the joint conjugation orbit. We then bound the
dimension of the set of samples admitting an annihilating row.
Finally we construct such a row at the threshold and prove that the
construction persists for generic samples. Our test uses ordinary
matrix commutators, with no nested brackets. The two ambient
dimensions need not agree. The choice of the same $c,B$ gives
the comparison its content.

\section{The joint orbit}\label{sec:orbit}

Write $\D_m=\{f:f\mid m,\ 1<f<m\}$ and put
\[
 U_m=\Span\{e_f:f\in\D_m\},\qquad
 T_m=\sum_{f\in\D_m}X_f,\qquad
 J_m=\im T_m=\Span\{w_f:f\in\D_m\}.
\]
These subspaces are invariant under all $X_d$, since $X_d w_f$
is $w_d$ for $1<d<f$, $d\mid f$, and zero otherwise. On $U_m$
the map $T_m$ is the strict divisibility matrix. It is zero on
the other coordinate vectors.

For the two systems together take the union of the rational labels
$x=f/m$ and $x=f'/m'$ from their respective index ranges. Define
\[
 \widehat X_x=(X_{xm},X_{xm'}),\qquad
 \widehat T=(T_m,T_{m'}),\qquad
 \A=\operatorname{alg}_+\{\widehat X_x\}.
\]
A component with an invalid index is zero. The subscript $+$ denotes
the algebra spanned by products of positive length. It is nilpotent
by strict triangularity. Use $G=I+\A$ and set
$\Y(g)=g(\exp\widehat T-I)g^{-1}$ for $g\in G$.

\begin{lemma}\label{lem:orbit}
The family $(N_m(y),N_{m'}(y))$ lies in $\Y(G)$ and is Zariski
dense there. With $k$ independent arguments the corresponding tuples
are dense in $\Y(G)^k$. Every component has image $J_m$ or $J_{m'}$,
respectively.
\end{lemma}
\begin{proof}
Use $\zeta=1+y$ and $mK_f(m\zeta)=K_{f/m}(\zeta)$.
The combined system in $y$ has coefficient
$D/y+A(y)$ with $D=\widehat T/(2\pi\ii)$ and $A$ holomorphic in
the common disc, taking values in $\A$. A fundamental matrix is
$g(y)y^D$ with $g(0)=I$. Indeed the recursion for the coefficients is
\[
 (nI-\operatorname{ad}D)g_n
     =\sum_{j=0}^{n-1}A_j g_{n-1-j}.
\]
The inverse on the left is a finite geometric sum times $1/n$
and has norm at most $C/n$. A majorant is the solution of
$u'=C(\sum_j\|A_j\|y^j)u$, $u(0)=1$, using a submultiplicative
norm with $\|I\|=1$. Thus $g(y)\in G$ and the monodromy formula
gives $\Y(g(y))$. Invariance of $J_m$ and the factorization of
$\exp T_m-I$ as $T_m$ times a unit give the assertion on images.

Transport along any path avoiding the poles lies in $G$ by the
finite iterated integral expansion. Modulo $\A^2$ the monodromy
about $\zeta=2x$ equals $I$ plus the sum of the $\widehat X_t$
for which $2x/t$ is an integer at least two. The largest label in
the sum is $x$. In the Zariski closure of the monodromy group, an
element $P$ gives $\exp(s\log P)$ for every complex $s$, by polynomial
dependence and the integer powers. Eliminating in increasing order
of $x$ gives lifts of $I+s\widehat X_x$ modulo $\A^2$.

Any nonzero product of generators has labels in a strict chain
with successive ratios integers greater than one. Each reverse
multiplication along the chain is zero in both components.
A nested group commutator of the lifts thus realizes $I$ plus
any scalar multiple of that product of length $l$ modulo $\A^{l+1}$.
Here the leading term of a group commutator in degrees $i,j$ is
the matrix bracket modulo $\A^{i+j+1}$. Matching successive
quotients in the finite filtration proves that the closure is $G$.

Differentiating $\Y(g(y))$ gives
\[
 \frac{\dd}{\dd y}\Y(g(y))=[D/y+A(y),\Y(g(y))],
\]
since $D$ commutes with $\exp\widehat T-I$. Its continuation
along a loop acts by conjugation by transport. Every polynomial
identity on the local family therefore holds on the entire orbit
by continuation and the group closure just proved. Varying one
argument at a time gives the product assertion. The same identity
argument works on real intervals.
\end{proof}

We may henceforth use $k$ independent variables $g_i\in G$.
The property that some test gives prescribed ranks is constructible
in the matrices, by minors and Chevalley's theorem \cite{Chevalley}.
The orbit and its products are irreducible as images of affine spaces.
A constructible dense subset contains a nonempty relative open subset.
Thus a generic assertion established on the $g_i$ and depending only
on the matrices transfers to the analytic family by
Lemma~\ref{lem:orbit}. This observation applies to the simultaneous
failure of all tests as well. Indeed a dense constructible
exceptional set would contain a nonempty open set whose inverse
image in $G^k$ is open and nonempty. A proper exceptional closure
in the orbit pulls back to a proper analytic subset by density.
For statements about dimensions, stratify the rank conditions on
the product of the orbit tuples and the Grassmannian into locally
closed sets. Fibre dimension has constructible level sets for
each stratum by \cite{Fibre}, and one takes the maximum over
finitely many strata.

\section{A filtration and the available input columns}\label{sec:filtration}

Use the first centre for notation, suppressing the subscript $m$.
The second uses the exchanged bounds. Index the basis of $U$ by
complements $u=m/f$. Write $|u|=i+j$ for $u=p^i q^j$, and set
\[
 \Gamma_s=\{u\in\D_m:|u|=s\},\quad
 h_s=1+\min(s,b,r-s),\quad
 w[u]=w_{m/u},\quad \tau_u=e_{m/u}^*|_J .
\]
Thus $|\Gamma_s|=h_s$ for $1\le s\le r-1$. Write $d\prec u$
if $d\mid u$ and $|u|=|d|+1$. Let $C_s$ have rows $\Gamma_s$,
columns $\Gamma_{s-1}$ and entries $\ind_{d\prec u}$.
In increasing order of the exponent of $q$, these are consecutive
bidiagonal arrays of ones. For $2\le s\le b$ they have full column
rank and one alternating row relation. For $b<s\le a$ they are
invertible, and for $a<s\le r-1$ they have full row rank with a
one-dimensional kernel spanned by an alternating vector. These facts
follow by successive elimination from either end and hold also on
exchanging the prime bounds.

Put $W_j=\Span\{w[u]:|u|\ge j\}$. In complement coordinates the
first part of $w[u]$ for $|u|=j$ is the column of $C_{j+1}$ at $u$.
Consequently
\begin{equation}\label{eq:graded}
 W_j/W_{j+1}\simeq\im C_{j+1},\qquad
 \dim J=a(b+1)-2,\qquad \dim W_3=\rho .
\end{equation}
Indeed, for $j<a$ those columns are independent. For $j\ge a$
all higher coordinate layers are filled by $W_{j+1}$ by descending
induction, since the higher cover matrices have full row rank.
Summing $\min(h_j,h_{j+1})$ for $1\le j\le r-2$ gives the middle
formula. Removing the first two layers gives the last.

\subsection{The restriction to the divisor coordinates}
On $U$, $T$ has entries $\ind_{d\mid u,\ d\ne u}$ in row $u$,
column $d$. Keep the same symbol $T$ for this restriction.
The restrictions of elements of $G$ are precisely the pairs
$I+TM$ with $M_{u,d}$ arbitrary for $d\mid u$ and zero otherwise,
using identical entries for common pairs of labels. Indeed a product
that acts nontrivially on $U$ must have all its indices in $\D_m$.
Its restriction has the form
\[
 Y_{u,d}=w[u]e_{m/d}^*,\qquad d\mid u .
\]
The diagonal case is a generator and the strict case a product of
two generators with labels $1/u,1/d$. Intermediate labels in any
longer product correspond to divisors between $d$ and $u$, so its
other component has the required common value whenever both ends
are present. This proves both inclusions, allowing redundant entries
of $M$ when columns of $T$ are dependent.

For one sample define
\begin{equation}\label{eq:F}
 V=\sum_{l\ge0}\frac{T^l}{(l+1)!},\qquad
 F(M)=(I+MT)V(I+TM)^{-1}.
\end{equation}
The finite expression for $N|_U$ is $TF(M)$, and
\[
 R=N|_J=\sum_{d\mid u} F(M)_{u,d}\, w[u]\tau_d .
\]
Only labels in $\D_m$ are used in such sums. The diagonal of $F$
is one, and for $d\prec u$ its entry is $1/2+z_u-z_d$ with
$z_u=M_{u,u}$. Every entry uses only the interval from $d$ to $u$.
Since $\tau_d w[t]=\ind_{t\mid d,\ t\ne d}$, we have
\[
 R_i W_j\subseteq W_{j+1},\qquad
 R(v)W_j\subseteq W_{j+2}\quad(v\in\Hh),\qquad
 R(v)=\sum_i v_iR_i .
\]

\subsection{Columns outside the divisor coordinates}
For each $u\in\D_m$ with $f=m/u$ composite, consider the columns
with $\gcd(e,m)=f$. They are exactly $e=jf$, $1\le j\le u$,
$(j,u)=1$. Call them the columns of $u$. Expanding conjugation
in products of generators yields
\begin{equation}\label{eq:private}
 N_i e_{jf}=F_{u,j}(i)w[u]+\sum_{\substack{u\mid t,\ t\ne u\\ t\in\D_m}}
                  F_{t;u,j}(i) w[t],\qquad F_{u,1}(i)=1.
\end{equation}
Here $F_{u,j}(i)$ denotes a column coefficient indexed by a multiplier
$j$, distinct from the entries of $F(M)$. Each contributing product
contains a factor indexed by a proper divisor of $m$. The initial
output index divides this factor's index and $e$, so it divides $f$.
At $e=f$ only the single factor $X_f$ contributes to the first
coefficient. This coefficient is unique since a maximal proper
divisor of $f$ occurs in none of the lower $w_d$ with $d\mid f$, $d<f$.

\begin{lemma}\label{lem:private}
For each centre separately, on a nonempty Zariski open subset the
entries $F_{u,j}(i)$ for $j>1$ can be varied independently to first
order while keeping all restrictions to $U$ fixed. For $j=2,3$
the variations can be made arbitrarily and simultaneously at any
point, with common variations at shared labels in the two systems.
\end{lemma}
\begin{proof}
For $e=jf$, $j>1$, conjugate by $I+sX_e$, using the paired
generator at label $j/u$. Since $e\nmid m$, $X_e$ kills $U$,
so this changes only column $e$, by $-sN_i w_e$. It fixes both
restrictions since $j/u$ in lowest terms has numerator greater than
one. In $N_i w_e$ the coefficient of $w[u]$ is
\begin{equation}\label{eq:slope}
 \sum_{\substack{d\mid j\\ d<j}}F_{u,d}(i).
\end{equation}
Only indices divisible by $f$ contribute, giving precisely this
sum. At identity conjugation it equals one. Finitely many nonvanishing
conditions therefore suffice for the first assertion. For $j=2,3$
the sum is identically one and the changes in the selected columns
can be performed successively.

There is also a choice of direction giving a constant coefficient
for composite $j$. Take a prime $\ell\mid j$ and use
$Y=X_{f\ell}X_{fj}=w_{f\ell}e_{fj}^*$ with the corresponding
joint lift. Both input labels have numerator greater than one in
lowest terms. Thus $YN_i=0$ and conjugation by $I+sY$ changes
only column $fj$, by $-sN_i w_{f\ell}$. The only proper divisor of
$f\ell$ divisible by $f$ is $f$, so the leading coefficient of
this change is exactly $-s$.
\end{proof}

In particular the vectors $(F_{u,j}(i))_{i=0}^{k-1}$ span a space
of dimension $\min(k,\varphi(u))$ generically, where $\varphi$ is
Euler's totient. If $k\le\varphi(u)$ for all $|u|\ge s$ with
$w[u]\ne0$, elimination in descending degree in \eqref{eq:private}
gives
\begin{equation}\label{eq:stack}
 \im\big(x\longmapsto (N_i x)_i\big)\supseteq W_s^k .
\end{equation}

For any $u$ with $\varphi(u)\ge4$ the preceding proof gives
independent changes of two leading coefficients with $j>1$ at
every point. Use $I+sX_{jf}$ if $j$ is prime and the two-factor
direction otherwise. Each change is confined to its own input
column and has slope $-1$. A shared rational label $j/u$ is
already in lowest terms, so the same choice works simultaneously
in both components.

There is one extra column when the primes are $3,Q$ with $Q\ge5$.
Conjugation by $I+sX_m$ (joint label $1$) fixes the restrictions
to $U$ and changes only column $m$ by $-sN_i w_m$. We have
\begin{equation}\label{eq:centre}
 N_iw_m\equiv w[3]+w[Q]\pmod{W_2}.
\end{equation}
Indeed $w_m$ sums the proper divisor inputs and $F(M)$ has
diagonal one. Write $A_u(i)$ for the coefficient of $w[u]$ in
$N_i e_m$ modulo $W_2$, $u=3,Q$. Thus $A_3(i)$ has slope $-1$
under this variation, independently of all private columns.

For $k\le3$ the inclusion in \eqref{eq:stack} holds for $s=1$
also in this case. First fill $W_2^k$ and then all $k$ copies
of $w[Q]$ modulo $W_2$ using the columns of $Q$. In the remaining
$w[3]$ coordinates the columns $m/3,2m/3,m$ give the all-ones
vector, $(F_{3,2}(i))_i$ and $(A_3(i))_i$. They span $\C^k$
generically by the two independent variations. All rank conditions
are open and can be imposed simultaneously in the two components.

\begin{lemma}\label{lem:common}
Modulo $W_{b+1}$ the images of \eqref{eq:test} in the two systems
have the same dimension for every common choice of coefficients.
\end{lemma}
\begin{proof}
The $w[u]$ with $|u|\le b$ give independent bases of the two
quotients by \eqref{eq:graded}. Pair the input columns by the
rational labels $e/m$, padding missing ones by zero. Expand both
tests in the common generators, using a common expression in the
algebra for each $g_i-I$. A product contributing to $w[u]$ starts
with $X_{m/u}$, so every successive index is an integer multiple of
$m/u$ and its rational label has denominator dividing $u$.
For $|u|\le b$, $u$ also divides $m'$ and $m'/u>1$. Thus the
same chain occurs in the other system, with the same coefficient
and the same terminal label. This includes the possible input
$e=m$. The quotient matrices coincide.
\end{proof}

\section{The differential associated with a row}\label{sec:row}

We need a condition that holds at every possible exceptional choice
of the test coefficients. For a nonzero row $\lambda\in W_3^*$ write
$l_u=\lambda w[u]$ for $|u|\ge3$ and extend $\lambda$ to $J$
arbitrarily. Assume $\lambda\ne0$ on $W_{b+1}$ when $b\ge2$.
Let $B_j$ be the degree $j$ divisors of all labels with $l_u\ne0$,
including the labels themselves. Let $h$ be the highest degree
occurring. Thus $\max(3,b+1)\le h\le r-2$. For $3\le j\le h$ put
\[
 D_{j-1}=\partial B_j=\{d:d\prec u\text{ for some }u\in B_j\},
 \qquad E_l=\Span\{\tau_d:d\in D_2\cup\cdots\cup D_{h-1}\}.
\]
Write $d_l=\dim E_l$. For a fixed support of the $l_u$ let $m_l$
denote the dimension of the family of possible projective rows on
$W_3$. The notation $B_j$ for sets is independent of the matrix $B$.

\begin{lemma}\label{lem:differential}
At every point of the orbit the differential of $g\mapsto\lambda R$
has image $E_l$ when restricted to one centre. For fixed independent
$v,w\in\Hh$, the equations $\lambda R(v)=\lambda R(w)=0$ impose
$2d_l$ independent conditions on the samples wherever they hold.
\end{lemma}
\begin{proof}
The diagonal terms in \eqref{eq:F} are fixed and $\tau_p=\tau_q=0$.
All varying terms therefore belong to $E_l$, independently of the
extension of $\lambda$. For the converse use left multiplication of
$g$ by $I+sY_{u,z}$, with the joint lift supplied in
Section~\ref{sec:filtration}. The resulting row derivative is
\begin{equation}\label{eq:var}
 \lambda[Y_{u,z},N]|_J
    =l_u e_{m/z}^*N|_J-(\lambda Nw[u])\tau_z ,
\end{equation}
where for smaller indices $l_u$ uses the extension.
If $u$ is maximal for divisibility in the support, the second
term vanishes. For any $z\in B_j$ choose such a multiple $u$.
By $N|_U=TF(M)$, the leading part of the first term after division
by $l_u$ is $\sum_{d\prec z}\tau_d$. The other terms have strictly
lower degree and belong to the preceding sets $D$.

Induct on $j$ starting at three. Break $B_j$ into maximal intervals
of consecutive $q$-exponents. On an interval the available sums
involve successive pairs of adjacent rows. An endpoint on a pure
power gives one row, from which successive subtraction gives all.
Otherwise let $z=p^i q^t$ be the left endpoint of the interval,
with $i,t>0$. A maximal support label containing $z$ must have
the form $U=p^i q^s$, since a larger $p$-exponent would put
$p^{i+1}q^{t-1}$ in $B_j$. Put $f=U/q$, $e=z/q$. Among the strict
multiples of $f$ in the support, $U$ is the only one. Indeed a
larger $p$-exponent gives the same excluded neighbour and a larger
$q$-exponent than $s$ contradicts maximality. Hence
$\lambda Nw[f]=l_U$ by the diagonal of $F(M)$.
Applying \eqref{eq:var} to $Y_{f,e}$ gives $-l_U\tau_e$ modulo
lower rows. This supplies the missing endpoint. Induction proves
the first assertion. For the second, the constant terms cancel in
both combinations. Each sample varies independently over $E_l$
at the level of differentials, and the two combinations have
coefficient rank two.
\end{proof}

\begin{lemma}\label{lem:cost}
For every support as above,
\begin{equation}\label{eq:cost}
 2d_l-m_l\ge c_* .
\end{equation}
\end{lemma}
\begin{proof}
Let $s_j=|B_j|$, $t_j=|\partial B_j|$. We have
\begin{align}
 m_l &\le -1+\sum_{j=3}^h(s_j-\ind_{j\ge a}),\label{eq:ml}\\
 d_l &\ge \sum_{j=3}^h(t_j-\ind_{\{j\le b+1,\ t_j=j\}}).
 \label{eq:dl}
\end{align}
For the first inequality, fix the higher values of the row and vary
degree $j$. By \eqref{eq:graded} the differences lie in the row
space of $C_{j+1}$. For $j\ge a$ its alternating constraint has all
coefficients nonzero and removes at least one parameter even after
restricting to $B_j$. At the top it also gives $s_h\ge2$ if
$h\ge a$. The final subtraction accounts for scaling.
For the second inequality evaluate $\tau_d$ with $d\in D_{j-1}$
on $w[\Gamma_{j-2}]$, meaning the list of $w[u]$ in that layer.
The resulting rows are rows of $C_{j-1}$, and lower degrees vanish
on these inputs. The only possible dependence is the full alternating
one indicated in \eqref{eq:dl}.

Thus the cost is at least $1+\sum_{j=3}^h c_j$, where
\[
 c_j=2t_j-s_j-2\ind_{\{j\le b+1,\ t_j=j\}}+\ind_{j\ge a}.
\]
Each interval of $s$ consecutive positions has $s+1$ immediate
divisors, less one for each end on a pure power. Distinct intervals
have disjoint sets of immediate divisors. In particular $t_j\ge s_j$
except for the full set of $j+1$ positions including both pure powers.
This gives the following lower bounds within the summation range.
\[
\begin{array}{lcc}
 \toprule
 \text{Degree}& s_j\ge1 & s_j\ge2\\
 \midrule
 3\le j\le b & \min(1,j-3)&\min(2,j-3)\\
 j=b+1<a & 1 &1\\
 j=b+1=a & 2 &\min(3,b)\\
 j>b+1 &1&2\\
 \bottomrule
\end{array}
\]
For example at $j=b+1$ we have $s_j\le j$, so the case $t_j=j$
contributes at least $j-2+\ind_{j=a}$. In the adjacent case
$h\ge a$, and the presence of two positions persists on taking
immediate divisors down to degree three. Summing the last column
through $b+1$ gives the three adjacent bounds including the initial
one. In the other case use the middle column through
$\max(3,b+1)$. This proves \eqref{eq:cost}.
\end{proof}

\section{Necessity for arbitrary skew coefficients}

Take $k<\kappa$. For $b\ge2$ and $|u|\ge b$ one has
$k\le\varphi(u)$ since $k\le\max(4,b+1)$ and
$\varphi(u)\ge2\cdot3^{b-1}$. For $b=1$ we have $k\le3$,
so the extra column in \eqref{eq:centre} covers the only possible
shortage. We can thus use \eqref{eq:stack} with $s=b$ in both
systems. Write
\begin{equation}\label{eq:columns}
 Z(c,B)=\sum_j\left(c_j I_J+\sum_i B_{ij}R_i\right)N_j .
\end{equation}
If $c_j\ne0$ for some $j$, the parenthesis is invertible on $W_b$
by nilpotence. If $c=0$ and some column of $B$ has nonzero sum,
the corresponding parenthesis maps $W_b$ onto $W_{b+1}$.
Indeed the leading map sends $w[\Gamma_s]$ by $C_{s+1}$
to combinations of $w[\Gamma_{s+1}]$, up to the nonzero sum.
These matrices have full row rank for $s\ge b$ and one lifts
successively to higher degrees. In both cases the image contains
$W_{b+1}$ and Lemma~\ref{lem:common} proves equality of ranks.

It remains to treat $c=0$, $B\ne0$ and $L=\im B\subseteq\Hh$.
Then $\dim L\ge2$ and $\im Z\subseteq W_3$. If the ranks differ,
one centre has a nonzero row $\lambda$ on $W_3$ annihilating $Z$ as in
Section~\ref{sec:row}. For $b\ge2$ this follows by
Lemma~\ref{lem:common}, since at least one image fails to contain
$W_{b+1}$. For $b=1$ use the smaller rank directly. Define
\[
 \mu_j=\sum_i B_{ij}\lambda R_i,\qquad
 \mu(x)=(\mu_j x)_j\in L\quad(x\in J).
\]
Indeed $\mu(x)=B^\tp(\lambda R_i x)_i$ and
$\im B^\tp=L$. We have $\sum_j\mu_j N_j=0$.
If $\mu=0$, then $\lambda R(v)=0$ for every $v\in L$.
A two-plane $\Pi\subseteq L$ suffices for the necessary conditions.
For fixed $\lambda,\Pi$ they impose $2d_l$ conditions by
Lemma~\ref{lem:differential}. The parameters for the row and plane
have dimension at most $m_l+2(k-3)$, since a two-plane in $\Hh$
has a chart with $2(k-3)$ entries. This is less than $2d_l$ by
\eqref{eq:cost}.

Suppose now $\mu\ne0$. Let
\[
 A=\{t:\mu(w[t])\ne0\},\quad
 J_0=\Span\{w[t]:t\notin A\},\quad H=\max_{t\in A}|t|.
\]
Select a set $S$ of one or two divisibility-maximal labels in $A$.
For $t\in S$ let $\ell_t$ be the line generated by $\mu(w[t])$.
Since these vectors lie in $L$, a two-plane $\Pi\subseteq L$
contains the selected lines, even if two lines coincide. Retain
the conditions
\begin{equation}\label{eq:planes}
 \begin{aligned}
 \lambda R(v)|_{J_0}&=0 &&(v\in\Pi),\\
 \lambda R(v)w[t]&=0 &&(t\in S,\ v\in\ell_t),\\
 \ell_t&\perp(F_{t,j}(i))_i &&(t\in S,\ j>1,\ j\le t,\ (j,t)=1).
 \end{aligned}
\end{equation}
Orthogonality here is bilinear. The first line follows from
$\mu|_{J_0}=0$ and $L=\im B$. For the second, put
$x=(\lambda R_iw[t])_i$. Then $\mu(w[t])=B^\tp x$ and
$x^\tp B^\tp x=0$. For the third, evaluate $\sum_i\mu_iN_i=0$
on a column of $t$ in \eqref{eq:private}. All strict multiples
of $t$ have zero $\mu$-value by maximality.

If $A=\{3\}$, the same identity on column $m$ yields
$\ell_3\perp(A_3(i))_i$, since $\mu$ kills $W_2$ and $w[Q]$.
Write $\epsilon=1$ in this case and $\epsilon=0$ otherwise.
For fixed row, plane and lines, the first two lines of
\eqref{eq:planes} cost at least
\[
 2d_l-2|A|+|S|
\]
conditions on the samples. Indeed the differential before imposing
them fills $\operatorname{Hom}(\Pi,E_l)$ by
Lemma~\ref{lem:differential}. A map satisfying them is determined
by its evaluations on $w[t]$ for $t\in A$, each a functional on
$\Pi$, with at most one free coordinate at each selected $t$.
This bound holds also when the $w[t]$ are dependent.

The last line and the possible extra column give
$\sum_{t\in S}(\varphi(t)-1)+\epsilon$ further independent
conditions, since the variations of Lemma~\ref{lem:private} and
\eqref{eq:centre} fix all restrictions and are independent across
samples and columns. The auxiliary lines cost at most $|S|$
parameters. It therefore suffices to choose $S$ with
\begin{equation}\label{eq:budget}
 \sum_{t\in S}(\varphi(t)-1)+\epsilon\ge2|A|.
\end{equation}

At most $j+1$ labels occur in degree $j$, so $2|A|\le H(H+3)$.
Every label of degree $H$ has totient at least $2\cdot3^{H-1}$, since
a mixed label has totient at least $8\cdot3^{H-2}$.
For $H\ge4$ a single top label suffices since
$2\cdot3^{H-1}-1\ge H(H+3)$, by induction. For $H=3$ choose
a top label other than $27$ if possible, of totient at least $24$.
If $27$ is the only top label then $|A|\le6$ and
$\varphi(27)-1=17$ suffices.

For $H=2$ two distinct active top labels give at least $5+7$
against $2|A|\le10$. A sole top label other than $9$ gives
at least $7$ against $2|A|\le6$. If the only top label is $9$,
include $Q$ as well when active, since it is maximal and adds at least
$3$ to the available $5$. Otherwise $|A|\le2$.
For $H=1$ take $S=A$. The two smallest possible contributions
are $1,3$, and the extra column supplies the missing condition
when only $3$ is active. This proves \eqref{eq:budget}.

For fixed support, $A$ and $S$, these differential counts apply
at every solution on the common open set of
Lemma~\ref{lem:private}. The dimension bound for fibres, followed
by projection away from the auxiliary parameters, gives dimension
at most
\begin{equation}\label{eq:incidence}
 \dim G^k + 2(k-3) - (2d_l-m_l)
 \le \dim G^k + 2(k-3)-c_*
\end{equation}
for the resulting pairs of sample tuples and planes. The same
bound holds when $\mu=0$. No parameter count for the original
skew matrix is needed because the conditions only refer to the
row, plane and selected lines. The finitely many supports, choices
of labels and two centres give a finite union. For $k<\kappa$
each projection to the samples has proper closure, since
$2(k-3)<c_*$. For $k<3$ the plane cannot exist. This proves
necessity for arbitrary skew rank.

For a single commutator with plane $\Pi\subset\Hh$, one has
$B=vw^\tp-wv^\tp$ and $L=\Pi$. The initial use of
\eqref{eq:stack} for the other coefficient choices is unnecessary.
Thus \eqref{eq:incidence} applies to these planes for every $k\ge3$.
Taking generic fibres over the samples gives the upper dimension
bound in Theorem~\ref{th:dimension}.

\section{Constructing the exceptional plane}\label{sec:construction}

Take $k=\kappa$, $g=k-3$, $H=\max(3,b+1)$. With the standard basis of $\C^k$ numbered from zero, take the
following basis of $\Hh$.
\[
 v=e_1-e_0,\quad w=e_2-e_0,\quad v_i=e_{i+2}-e_0
 \quad (1\le i\le g).
\]
We will vary $v,w$ by independently
adding multiples of the $v_i$. These are coordinates on a chart of
the Grassmannian.

We seek a row $\lambda$ on $W_3$ at the first centre such that
\begin{equation}\label{eq:solve}
 \lambda R(v)=\lambda R(w)=0
\end{equation}
and such that the horizontal concatenation $[R(v)\ R(w)]$ has
rank $\rho-1$ there and $\rho$ at the second centre.
For each construction we specify a fixed affine family of rows
and a fixed space $E\subset J^*$ containing the equations for all
these rows. We prove that the differential of \eqref{eq:solve}
onto $E^2$ in the row and plane coordinates is surjective at a
solution. By the complex implicit function theorem, all nearby
sample tuples then admit a solution with the same nonvanishing
minors. This is an open set in the complex topology, hence Zariski
dense. Constructibility gives the required generic conclusion.

\subsection{Keeping the row zero}
Set the first sample $M_0=0$ and let the next two be the samples
for $v,w$. At the initial row, only degree $H$ values $l_U$
can be nonzero among degrees at least three. Changing $M_{U,z}$
by one adds to $l F(M)$ the row
\begin{equation}\label{eq:tri}
 l_U\big(TV(I+TM)^{-1}\big)_{z,*},
\end{equation}
where $l$ can be truncated to degrees $3,\ldots,H$ for the
equations on $J$. Indeed the change of $TM$ occurs only in rows
of degree greater than $H$. The indicated row has coefficient one
at each immediate divisor of $z$ and all remaining entries at lower
degrees. Thus the equations will be solved by successive choices
of entries in the top rows. These choices are polynomial in the
unused entries because the pivots are constant. The solutions so
parameterized form an irreducible affine family, with shared entries
always carried over to the second centre. We may verify finitely
many open conditions by different specializations in this family.

\subsection{Ranks of the leading blocks}
In each difference of samples let $z_j$ denote the vector of
differences of the diagonal entries of $M$ in degree $j$.
From \eqref{eq:F} the map on inputs $w[\Gamma_{j-2}]$ with outputs
in $W_j/W_{j+1}$ is represented by
\begin{equation}\label{eq:block}
 C_{j+1}\big(\diag(z_j)C_j-C_j\diag(z_{j-1})\big)C_{j-1}.
\end{equation}
Concatenate these blocks for the two differences. Their ranks sum
to a lower bound on the full rank by the triangular filtration.
Choose inputs giving independent leading images at each degree.
Projecting a relation to its lowest occurring degree shows
successively that all coefficients vanish.

For $3\le j\le b$ the concatenated block generically fills the
target of dimension $h_j$. Here is a direct verification.
Since $C_{j+1}$ is injective, fix a nonzero row on its columns
with support $S\subseteq\Gamma_j$. The variations of $z_j$
give the sums of immediate divisor rows of $C_{j-1}$ for the
positions in $S$, up to their nonzero coefficients.
For a consecutive interval in $S$ meeting a pure power these
sums give all the relevant rows by subtraction. For an interval
starting at a mixed position of $q$-exponent $i$, varying the
entry of $z_{j-1}$ at exponent $i-1$ gives that row alone up
to a nonzero scalar, since the preceding position is absent.
Thus each difference gives $|\partial S|-\ind_{|\partial S|=j}$
conditions. Twice this number exceeds $|S|-1$ by the count in
Lemma~\ref{lem:cost}. Varying the projective row proves the claim.
All parameters here lie below $H$ and remain free.

For $j>H$ through $r-2$, one difference with $z_j$ all ones and
$z_{j-1}=0$ suffices. The three cover matrices have full row rank.
When $j=H+1$ this specialization is compatible with the top
constraints by setting all entries of degree at most $H$ to zero.
It remains to check $j=H$ and the differential in each construction.

\section{Exponents differing by at least two}\label{sec:far}

Here $H<a$. Prescribe $l_U=1$ at $U=p^H$ and all other visible
values zero. Such a row exists by \eqref{eq:graded}, taking it to
vanish on $W_{H+1}$. In each of the two samples set the coefficients
of $\tau_{p^s}$ in the corresponding row difference to zero for
$s=H-1,\ldots,2$, using $M_{U,p^{s+1}}$ in this order.
Formula \eqref{eq:tri} gives unit pivots. The second centre has
no label $U$, so the variables used in this elimination occur
only at the first centre.

\subsection{The critical block}
Set the potentials below degree $H$ to zero. For $b\ge2$ take
the first difference in degree $H=b+1$ equal to one at
$q$-exponents $1,\ldots,b$ and zero elsewhere. Take the second
difference equal to one only at $q^{b+1}$ in the second centre.
These assignments satisfy the top constraints. At the first
centre the rows $1,\ldots,b$ of $C_{b+1}C_b$ form the tridiagonal
matrix of size $b$ with diagonal two and adjacent entries one.
Its determinant is $b+1$ by the two-term recurrence.
At the second centre the same rows occur, and the last row in
the second difference adds one rank. The factor $C_{b+2}$ is
invertible. For $b=1$ the matrices $C_2,C_3,C_4$ are invertible.
Use the first difference equal to one in degree three except at
$p^3$, where it is zero. This exceptional position is absent from
the other centre. Thus in every case the critical block is short
by one row at the first centre and full at the second.

\subsection{The differential}
If $H=3$ the equations take values in the line spanned by
$\tau_{p^2}$ in each component. The free sample $v_1$ can give a
nonzero coefficient on that line by \eqref{eq:tri}. Adding it
separately to $v,w$ gives both pivots.

Suppose $H=b+1\ge4$. Allow the values $l_u$ to vary freely on
$\Gamma_3$ and at $p^4,\ldots,p^b$, keeping the initial top
row. By \eqref{eq:graded} these are valid row coordinates.
The equations lie in
\[
 E=\Span\{\tau_d:d\in\Gamma_2\}
       +\Span\{\tau_{p^s}:3\le s\le b\}.
\]
The first span has dimension two and each successive row adds
one dimension by its first nonzero layer. The four degree-three
variables supply the four bottom equations. Indeed set the two
degree-two potentials to zero and take the pairs of degree-three
potentials in order to be
\[
 (1,0),\quad(0,1),\quad(1,0),\quad(0,1).
\]
On inputs $w[\Gamma_1]$ the four rows of $C_3C_2$ are
$(1,0),(2,1),(1,2),(0,1)$. The first and third are independent,
as are the second and fourth.

There are $n=b-2$ remaining positions $s=3,\ldots,b$ in each
component. The $n-1$ row variables at degrees $j=4,\ldots,b$
can have arbitrary entries in positions $s<j$ and zero elsewhere,
independently for the two components. In fact the change from the
baseline of the $(p^j,p^s)$ entry of $F(M)$ is
\[
 M_{p^j,p^{s+1}}-M_{p^{j-1},p^s}
   +\text{terms using intervals of length less than } j-s-1 .
\]
This follows by expanding \eqref{eq:F}, since a term with an
$M$ also uses a strict step from $T$. Prescribe the entries by
increasing $j-s$ and then increasing $j$, with the first displayed
variable as pivot. This leaves degree three fixed.

Here $g=\ceil{(b-1)/2}\le n$. Prescribe $\lambda R(v_i)$ on the
last $g$ positions as the corresponding coordinate rows, zero on
the other pure positions, by \eqref{eq:tri}. Varying the plane
gives both pivots at each of these positions. For position
$i=1,\ldots,n-g$ use row variables numbered $2i-1,2i$ in increasing
degree for the two pivots. This is allowed by the triangular pattern
since $2i-1\ge i$ and $2(n-g)\le n-1$. Together with the bottom
equations this gives the required surjection onto $E^2$.

\section{Adjacent exponents}\label{sec:near}

Let $a=b+1$, so $b\ge2$ and $H=b+1$. In degree $H$ choose
\[
 l_U=l_{U'}=1,\qquad U=p^{b+1},\quad U'=p^bq ,
\]
and let the remaining visible values vanish. The two adjacent
entries annihilate the alternating kernel of $C_{H+1}$.
Equation \eqref{eq:graded} therefore gives a row vanishing on
$W_{H+1}$ with these values. In descending order $s=b,\ldots,2$
use the two entries
\[
 M_{U,p^{s+1}},\qquad M_{U',p^s q}.
\]
Their leading changes by \eqref{eq:tri} are $\tau_{p^s}$ and
$\tau_{p^s}+\tau_{p^{s-1}q}$, respectively. Lower changes are in
the same two chains of divisors. Thus they solve \eqref{eq:solve}
in each sample, and the second entry at each step is shared.

\subsection{The critical block}
Write $z_{j,i}$ for a potential of degree $j$ at $q$-exponent $i$.
The equations at the highest degree read
\[
 z_{H,1}=z_{b,1},\qquad z_{H,0}=2z_{b,0}-z_{b,1}.
\]
Only the first constraint is shared. In the first difference set
$z_b=0$ and take $z_{H,i}=\ind_{i\ge2}$ in both centres. In the
second take both layers zero. The retained rows of $C_{b+1}C_b$
have indices $2,\ldots,b$ and $2,\ldots,b+1$, respectively.
The row of index $i$ has a one in column $i-2$ and other entries
only in columns $i-1,i$ when present. These rows have ranks $b-1,b$.
Multiplication by $C_{b+2}$ preserves each rank since its alternating
kernel has full support and at least one position was removed.

\subsection{The differential}
Keep the top values fixed. Allow every row value in degrees three
and four strictly below $H$ to vary. In degrees $5\le j\le b$
allow just the positions $p^j,p^{j-1}q$. These variations are
independent by \eqref{eq:graded}. The equations lie in the space
$E$ spanned by the rows
\begin{equation}\label{eq:pairrows}
 \tau_{p^s},\quad \tau_{p^{s-1}q}\qquad(2\le s\le b)
\end{equation}
together with all of $\tau_{\Gamma_2}$, and all of $\tau_{\Gamma_3}$
if $b\ge4$. This follows by taking strict divisors of the allowed
support. At degree two the pair spans the entire two-dimensional
space. At degree three the pair contributes two dimensions for
$b=3$, while the full layer contributes three for $b\ge4$.
Indeed the alternating relation on $w[\Gamma_2]$ then holds modulo
the span at degree two, since the residual row is supported on
the two inputs $w[\Gamma_1]$. Each later degree contributes two,
as seen on $w[\Gamma_{s-1}]$.

For each extra sample the values of the initial row on its
difference can be assigned freely in the span of \eqref{eq:pairrows},
by the same descending elimination. We choose such values to
occupy designated single positions. They give one pivot in each
component by variation of the plane.

At $s=b$ assign two extra samples to the pair of top positions.
When $b=2$ this finishes the calculation. For $4\le s<b$ assign
one further sample to the mixed position at each degree. In the
pure position the two row variables at degree $s+1$ have entries
\[
 z_{s+1,0}-z_{s,0},\qquad z_{s+1,1}-z_{s,0}
\]
in each component, by \eqref{eq:F}. These two pairs of entries can
give an invertible two by two matrix since the potentials below $H$
are free.

When $3<b$, assign another sample to $\tau_{p^2q}$. In degree
three modulo the lower space and this position put $A=\tau_{p^3}$,
$D=\tau_{q^3}$. Then $\tau_{pq^2}=-A+D$ by the alternating
relation. With degree-three potentials zero, the degree-four row
variables at indices $0,1,3,4$ give the directions
\[
 A,\quad A,\quad -A+2D,\quad D
\]
multiplied by their respective potentials. Assign indices $0,3$
to the first difference and $1,4$ to the second. These give four
pivots. Finally, for $b>2$ the four bottom equations are handled
by the degree-three variables exactly as in Section~\ref{sec:far}.

Each diagonal minor just used is nonzero on an open subset of
the same irreducible family after the top equations are solved.
For instance, setting degree-three potentials to zero for the
degree-four calculation is compatible with proving nonvanishing
of a different minor at nonzero degree-three potentials.
Lower terms are eliminated in descending degree. The number of
extra samples is $2+\max(0,b-3)=g$. This proves surjectivity onto
$E^2$ in the adjacent case.

\section{From the restricted maps to a single commutator}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
In both constructions the leading blocks give ranks at least
$\rho-1,\rho$ for the restricted concatenations. Their images lie
in $W_3$ and the first is annihilated by the nonzero row in
\eqref{eq:solve}. Thus the ranks are exact.

It remains to realize these ranks with the same input vector for
the two factors of the commutator in each system. 
For each label with $\varphi(u)\ge4$ and $f=m/u$ composite,
choose two columns $jf$ with $j>1$ coprime to $u$. The
constant-slope directions of Lemma~\ref{lem:private}, including
the two-factor direction for composite multipliers, let their
coefficient vectors induce independent functionals on
$\Pi=\Span(v,w)$ at the prescribed restrictions. Each determinant
is a nonzero polynomial in the column parameters. The finitely
many nonvanishing conditions hold simultaneously on an open set,
including those for the other centre, since common labels use the
same parameters. Both restricted systems remain fixed.

In descending degree, the two columns generate both copies of
$w[u]$ modulo $W_{|u|+1}\oplus W_{|u|+1}$ in the stacked map
below. Higher terms are already available at each step, so
dependencies among generators at the same degree cause no loss.
When the primes are $3,Q$, first generate both copies of $w[Q]$
modulo the higher layers. For $u=3$ use columns $2m/3$ and $m$.
the two coefficient vectors $(F_{3,2}(i))_i,(A_3(i))_i$ can
also be made independent on $\Pi$ by \eqref{eq:centre} and
Lemma~\ref{lem:private}. The $w[Q]$ terms can be eliminated.
In all cases we obtain
\[
 V_m\longrightarrow J^2,\qquad
 x\longmapsto\big(N(w)x,N(v)x\big)
 \quad\text{surjective}
\]
and likewise at $m'$. Consequently
\[
 [N(v),N(w)]x=R(v)N(w)x-R(w)N(v)x
\]
has the full image of the restricted concatenation.

All these extra conditions are open and the differential in the row
and plane variables is unchanged. The implicit function argument
of Section~\ref{sec:construction} applies to arbitrary variations
of the full joint samples, since the fixed spaces $E$ contain the
equations for all such samples. The transfer in
Section~\ref{sec:orbit} gives the upper bound on the original
analytic family. Together with the lower bound this proves the
theorem.
\end{proof}

\section{Dimension and a finite case}

\begin{proof}[Proof of Theorem~\ref{th:dimension}]
The upper bound is \eqref{eq:incidence}. For the reverse bound
use the constructed solution, keeping the normalization of the
row at $p^H$. Let $m_0$ count the variable row coordinates
and $e=\dim E$. For adjacent exponents with $b=2$, allow one
additional variable by taking, in increasing order of the exponent
of $q$, the three degree-three values $(1,1+t,t)$ near $t=0$.
They annihilate the alternating kernel. The equations still take
values in the same two-dimensional space of degree-two rows in
each component. The four plane pivots already proved remain
available at $t=0$.

The counts from Sections~\ref{sec:far} and~\ref{sec:near} are
\[
 \begin{array}{lccc}
 \toprule
 \text{Range}&m_0&e&2e-m_0\\
 \midrule
 a\ge b+2,\ b\le2&0&1&2\\
 a\ge b+2,\ b\ge3&b+1&b&b-1\\
 a=b+1,\ b=2&1&2&3\\
 a=b+1,\ b=3&4&4&4\\
 a=b+1,\ b\ge4&2b+1&2b-1&2b-3\\
 \bottomrule
 \end{array}
\]
For instance in the last row there are $4+5+2(b-4)$ variable
values and $2+3+2(b-3)$ independent positions.
Thus $2e-m_0=c_*$ in every case.

For $k>\kappa$ extend the two chosen coefficient vectors by zeros.
Use a full local chart on $\operatorname{Gr}(2,\Hh)$ of dimension
$2(k-3)$. The earlier plane variations remain in the chart, so
the same Jacobian minor is nonzero. The spaces $E$ contain the
row equations for all additional samples as well. The implicit
function theorem gives, for every nearby sample tuple, a local
solution manifold of dimension $2(k-3)+m_0-2e$ in the row and
plane variables. Keep the nonvanishing minors that give the
two ranks in Theorem~\ref{th:main}. The first commutator has
image of codimension one in $W_3$. Its annihilating row with
the chosen normalization is unique and locally recovered by
minors. Projection to the plane therefore preserves the dimension
of this manifold. The corresponding algebraic fibre has at least
this dimension on a nonempty complex open set of samples.
Constructibility of fibre dimensions and the transfer in
Section~\ref{sec:orbit} give the lower bound for generic analytic
samples. The last assertion follows by substituting $k=\kappa$.
\end{proof}

\begin{corollary}\label{cor:two}
For $p,q\ge5$, $a\ge4$ and $b=1$ there are exactly two separating
planes at four generic samples. One gives each ordering of the
ranks $\rho-1,\rho$.
\end{corollary}
\begin{proof}
Now $k=4\le\varphi(u)$ at every label, so \eqref{eq:stack}
fills $J^4$. If a plane separates, at the centre of smaller
rank an annihilating row must satisfy $\lambda R(\Pi)=0$ by
\eqref{eq:columns}. Only supports of cost at most
$2(k-3)=2$ can occur generically, by \eqref{eq:incidence}.
Each degree in the cost sum of Lemma~\ref{lem:cost} contributes
at least one. Hence $h=3$. At the first centre the only labels
in that degree are $p^3,p^2q$. Support containing $p^2q$ has
two immediate divisors and contributes at least two at degree
three, giving total cost at least three. The only possible row
is therefore supported at $p^3$, up to scalar.

For this row $\lambda R(v)$ on $v\in\Hh$ equals
$\tau_{p^2}$ times the linear functional with coefficients
$z_{p^3}(i)-z_{p^2}(i)$ from the diagonals of the samples.
It is generically nonzero by the free diagonal entries, so its
kernel in the three-dimensional $\Hh$ is a unique plane.
Exchanging the centres yields at most one plane in the opposite
order. Theorem~\ref{th:main} applied in both orders supplies
both, and they are distinct because the rank inequalities are
opposite.
\end{proof}

\begin{example}
At $(a,b)=(8,7)$ the least number of points is nine and the ranks
are $56,57$. At $(a,b)=(9,6)$ the least number is six with ranks
$55,56$. The total exponent is fifteen in both cases. The theorem
is uniform in the two primes. In particular $(a,b)=(13,12)$
requires fourteen points even when the primes are $3$ and $5$.
The separating set at the threshold has dimension one in all
three examples. In contrast, $(a,b)=(10,5)$ has the same total
exponent, requires five points and has a finite separating set.
\end{example}

\subsection*{Finite checks}
The numerical examples admit checks on small matrices even when
the dimensions of the original systems are large. The script \texttt{anc/check.py}
uses the two strict divisibility matrices on $U$ and
$F(M)-F(0)$ from \eqref{eq:F}. If $D_i=F(M_i)-F(0)$ for the
noninitial samples, the restricted concatenation has the rank of
\[
 T[\,D_1T\ \ D_2T\,].
\]
For each movable row value, the corresponding Jacobian row is the
same row of $[\,D_1T\ \ D_2T\,]$. For $i\ge3$, insert $lD_iT$
in either half of a row with zeros in the other half. These are
exactly the derivatives for changes of the plane. In all these
computations $l$ uses the complement labels.

The script uses reduction modulo $1009$ after solving the top
equations by the unit pivots of \eqref{eq:tri}. In the tested
degrees the factorial denominators are units. Every nonzero minor
therefore gives a nonzero minor in characteristic zero by lifting
the free coordinates and repeating the polynomial elimination.
For $(8,7),(9,6),(13,12)$ the three Jacobian ranks are $26,12,46$,
respectively. A separate finite minimization checks the support
bound by adjoining one layer at a time and requiring the previous
layer to contain all immediate divisors. These checks illustrate
the argument in finite degrees.

The script \texttt{anc/check\_planes.py} verifies the small-degree
column counts in \eqref{eq:budget} and the extra column for
$3,5$. It checks the parameter counts in the dimension proof
and the two kernel planes of Corollary~\ref{cor:two} on finite
examples. Both scripts and their outputs are in \texttt{anc/}.

\newpage
\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the geometry of divisibility and the use of local monodromy to distinguish integers as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite checks and preparation of the English manuscript. This included extending the threshold to distinct odd primes, deriving the dimension of the separating set and counting the planes when the smaller exponent is one. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}